\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The exact Rosenthal-type bound for mean-zero random variables and p > 4}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\E}{\mathsf E}
\newcommand{\PP}{\mathsf P}
\newcommand{\RR}{\mathbb R}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\pw}[1]{^{\langle #1\rangle}}

\title[The exact Rosenthal-type bound for $p>4$]{The exact Rosenthal-type bound for mean-zero random variables and $p>4$}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $S$ be a sum of independent random variables $X_1,\dots,X_n$ with mean zero, and let $A=\sum E|X_i|^p$ and $B=\sum E X_i^2$. We show that for $p\ge4$ the supremum of
$E|S|^p$ for given $A$ and $B$ is $c^pE|\Pi-\lambda|^p$, where $\Pi$ is a Poisson variable with mean $\lambda$, $c^p\lambda=A$ and $c^2\lambda=B$. So the best constant in Rosenthal's
inequality $E|S|^p\le C\max(A,B^{p/2})$ is $e^{-1}\sum_k|k-1|^p/k!$, as Ibragimov and Sharakhmetov conjectured in 2001. Together with a companion paper for $p\le4$ this settles
the question for all $p>2$. New is the range $4<p<5$, which Pinelis left open in 2015. For $p\ge5$ Pinelis stated the formula in a more general form, with an additional independent
summand. We show by an example that the general form is not true, and that one step of its proof fails. The formula without the additional summand is true, and we give a new short proof
for $p\ge5$. The proof for $4<p<5$ is computer-assisted: it reduces the claim to two inequalities for explicit integrals with two parameters, and these are verified by two
programs without common code, one of them with interval arithmetic and outward rounding.
\end{abstract}

\maketitle

\section{Introduction}

Add $n$ independent random errors $X_1,\dots,X_n$ with mean zero. How large can the sum $S=X_1+\dots+X_n$ be? The mean of $S^2$ is exactly the sum of the numbers $\E X_i^2$. For the
moments $\E|S|^p$ with $p>2$, which give more weight to rare large values, there is no such formula. But Rosenthal \cite{Rosenthal} proved in 1970 that two simple numbers control them:
\begin{equation}\label{eq:rosenthal}
  \E|S|^p\le C_p\max\bigl(A,B^{p/2}\bigr),\qquad A=\sum_{i=1}^n\E|X_i|^p,\qquad B=\sum_{i=1}^n\E X_i^2 ,
\end{equation}
where $C_p$ depends on $p$ only, and not on $n$ or on the distributions. The inequality comes from the geometry of Banach spaces, and it is a standard tool in probability theory and
statistics. The \emph{best constant} is the smallest $C_p$ for which \eqref{eq:rosenthal} is always true. The companion paper \cite{Companion} finds it for $2<p\le4$. Here we treat
$p\ge4$, where the answer has a different form.

Let $\Pi_\lambda$ be a Poisson variable with mean $\lambda$, that is, $\PP(\Pi_\lambda=k)=e^{-\lambda}\lambda^k/k!$ for $k=0,1,2,\dots$. For $A,B>0$ let $c,\lambda>0$ be the numbers with
\begin{equation}\label{eq:cl}
  c^p\lambda=A,\qquad c^2\lambda=B,\qquad\text{that is,}\quad c=(A/B)^{1/(p-2)},\quad\lambda=B/c^2 .
\end{equation}

\begin{theorem}\label{thm:main}
Let $p\ge q\ge4$ and $A,B>0$. The supremum of $\E|X_1+\dots+X_n|^q$, over all $n$ and all independent real random variables $X_1,\dots,X_n$ with mean zero, $\sum\E|X_i|^p=A$ and
$\sum\E X_i^2=B$, is
\[
  c^q\,\E|\Pi_\lambda-\lambda|^q=c^q\,e^{-\lambda}\sum_{k=0}^\infty\frac{|k-\lambda|^q\,\lambda^k}{k!}\,.
\]
\end{theorem}

The main case is $q=p$. In words: in the worst case all errors are of the same kind. Each of them is equal to $c$ with a very small probability, and otherwise it has a value just below
$0$. There are so many of them that on average $\lambda$ of them are equal to $c$. For $p<4$ the worst case is a normal error plus one error that is very rare and very large.
Table~\ref{tab:all} shows both results.

\begin{table}[ht]
\centering
\begin{tabular}{@{}cccc@{}}
\toprule
range & supremum of $\E|S|^p$ & best constant in \eqref{eq:rosenthal} & where\\
\midrule
$2<p\le4$ & $A+B^{p/2}\,\E|Z|^p$ & $1+\E|Z|^p=1+\pi^{-1/2}\,2^{p/2}\,\Gamma\bigl(\frac{p+1}2\bigr)$ & \cite{Companion}\\
\addlinespace
$p\ge4$ & $c^p\,\E|\Pi_\lambda-\lambda|^p$ & $\E|\Pi_1-1|^p=e^{-1}\sum_{k\ge0}|k-1|^p/k!$ & this paper\\
\bottomrule
\end{tabular}
\caption{The exact bound for all $p>2$. Here $Z$ is a standard normal variable. For $p\le3$ the first line is due to Tyurin and Pinelis, see \cite{Companion}. For $p=4$ both lines give $A+3B^2$.}\label{tab:all}
\end{table}

\begin{corollary}\label{cor:constant}
For $p\ge4$ the best constant in \eqref{eq:rosenthal} is $\E|\Pi_1-1|^p$.
\end{corollary}

For example, the best constant is $2.5958$, $3.1501$, $4$, $6.6771$, $11.7358$ and $41$ for $p=3$, $3.5$, $4$, $4.5$, $5$ and $6$ (rounded). For $p\ge4$ a coin shows that it cannot be smaller: let the coin show heads with probability $1/n$, throw it $n$ times, and let $S$ be the
number of heads minus $1$. Then $S$ is a sum of $n$ independent errors with mean zero. If $n$ is large, then $A$ and $B$ are close to $1$, and $\E|S|^p$ is close to $\E|\Pi_1-1|^p$.

\smallskip\noindent\emph{What was known.} For symmetric $X_i$, which means that $X_i$ and $-X_i$ have the same distribution, and $p>4$ the extremal variable is a difference of two Poisson
variables (Utev \cite{Utev}). If the $X_i$ only have mean zero, then the supremum was found for $p=4,6,8,\dots$ by Bestsennaya and Utev \cite{BU}. Ibragimov and Sharakhmetov
\cite{IS01} found the best constant for these $p$, and conjectured that it is $\E|\Pi_1-1|^p$ for all $p\ge4$ (p.~130 there; see also \cite{NO}, where these numbers are studied). Pinelis \cite[Theorem~1.3]{P15} stated the formula
of Theorem~\ref{thm:main} for $p\ge q\ge5$, in a more general form with an additional independent summand. About the rest Pinelis wrote: \emph{The cases $p\in(3,4)$ and $p\in(4,5)$
remain open.} The first case is settled in \cite{Companion}, the second one here. So Corollary~\ref{cor:constant} completes the proof of the conjecture.

In Section~\ref{sec:extra} we show that the more general form in \cite{P15} is not true. The example is a variable with four values, for $p=5$. We also show which step of the proof in \cite{P15}
fails. The same step is used there when there is no additional summand. In that case the formula is true, and Section~\ref{sec:five} has a new proof for all $p\ge q\ge5$. It is short, and
it needs no computer. The basic idea of \cite{P15}, to change the jumps of an infinitely divisible variable step by step, is also the basis of our proof.

\smallskip\noindent\emph{What rests on a computation.} The proof for $4<q<5$ is computer-assisted. In Section~\ref{sec:four} we reduce the claim by hand to Proposition~\ref{prop:two}. It says that
two explicit integrals, which depend on two parameters, are never negative. Section~\ref{sec:computer} proves some cases of this proposition by hand. The other cases are verified by two programs without common code. Both compute
lower bounds for whole boxes of parameters, and one of them uses interval arithmetic with outward rounding. Nothing else in this paper depends on a computer, in particular not the result for $q\ge5$ and not Proposition~\ref{prop:extra}.

\section{An additional summand}\label{sec:extra}

Let $Y$ be a further random variable that is independent of $X_1,\dots,X_n$. Theorem~1.3 in \cite{P15} says: if $p\ge q\ge5$, $\E|Y|^q<\infty$ and $\E Y=0$, then the supremum of
$\E|Y+S|^q$ for given $A$ and $B$ is the larger one of the two numbers $\E|Y+c(\Pi_\lambda-\lambda)|^q$ and $\E|Y-c(\Pi_\lambda-\lambda)|^q$, with $\Pi_\lambda$ independent of $Y$.

\begin{proposition}\label{prop:extra}
Let $p=q=5$, and let $Y$ have the values $-10$, $1$, $70$ and $0$ with the probabilities $0.090$, $0.830$, $0.001$ and $0.079$. Let $X_1$ be independent of $Y$, with the values $16$, $-12$ and $0$ and the probabilities $3\theta$, $4\theta$ and $1-7\theta$. Then $\E Y=\E X_1=0$. If $\theta>0$ is
small enough, then $\E|Y+X_1|^5$ is larger than both numbers $\E|Y\pm c(\Pi_\lambda-\lambda)|^5$, where $c$ and $\lambda$ belong to $A=\E|X_1|^5$ and $B=\E X_1^2$.
\end{proposition}

\begin{proof}
For $x\ne0$ let $J(x)=x^{-2}\,\E\bigl(|Y+x|^5-|Y|^5-5x\,Y|Y|^3\bigr)$. For $10\le x\le70$ a short computation gives
\begin{align*}
  J(x)&=x^3+147.3x+2538.3+9000x^{-1}-18000x^{-2},\\
  J(-x)&=0.998x^3+0.7x^2+49.3x+4321.7+8.3x^{-1}-1.66x^{-2} .
\end{align*}
So $J(16)=9483.28..$ and $J(-12)=6739.32..$. Since $\E X_1=0$, we have
\[
  \E|Y+X_1|^5-\E|Y|^5=3\theta\cdot16^2J(16)+4\theta\cdot12^2J(-12)=1344\,\theta\cdot8307.30.. .
\]
Now $B=1344\,\theta$ and $A=4141056\,\theta$. So $c^3=A/B=21568/7$, and $c=14.551..$ does not depend on $\theta$. The variable $\Pi_\lambda$ with the mean $\lambda=B/c^2$ is $0$ or $1$, except on an event of probability $O(\theta^2)$. Hence
\[
  \E|Y\pm c(\Pi_\lambda-\lambda)|^5-\E|Y|^5=\lambda c^2J(\pm c)+O(\theta^2)=1344\,\theta\,J(\pm c)+O(\theta^2),
\]
and $J(c)=8296.3..$, $J(-c)=8262.8..$. Both are smaller than $8307.3$.
\end{proof}

The program \file{counterexample.py} shows with exact fractions that $\theta=10^{-5}$ is small enough. There $\E|Y+X_1|^5=1689812.480..$, and both other numbers are less than $1689812.361$. All quantities depend continuously on $p$ and $q$, so the same $Y$ and $X_1$ are also an example for $p$ and $q$ a little larger than $5$. In the same way one can
check other exponents. For $p=q=7$ let $Y=-10$, $1$, $35$, $0$ with the probabilities $0.0875$, $0.84$, $0.001$, $0.0715$ and $X_1=15$, $-17$, $0$ with the probabilities $17\theta$, $15\theta$, $1-32\theta$. For $p=q=4.5$ let $Y=-10$, $1$, $60$, $0$ with the probabilities
$0.1$, $0.82$, $0.003$, $0.077$ and $X_1=13$, $-9$, $0$ with the probabilities $9\theta$, $13\theta$, $1-22\theta$.

\smallskip\noindent\emph{Why this happens.} The number $J(x)$ measures how much a rare error of size $x$ adds to the fifth moment, if its variance is given. At $x=12$ a negative error adds more: $J(-12)>J(12)=6658.9..$. At $x=16$ a positive error adds more: $J(16)>J(-16)=9378.0..$. Near the size where both add the same,
a mixture of smaller negative errors and larger positive errors wins.

\smallskip\noindent\emph{The step that fails.} Proposition~2.11 in \cite{P15} excludes such mixtures. In its proof a measure $H$ with masses at two points $c_1>0$ and $-c_2<0$ is changed to $H+t\Delta_\tau$ with
$\Delta_\tau=\delta_{\tilde c_1}+\delta_{-\tilde c_2}-\delta_{c_1}-\delta_{-c_2}$, where $\tilde c_1$ and $\tilde c_2$ are close to $c_1$ and $c_2$. The proof shows that a certain moment has a positive second derivative with respect to $t$ at $t=0$, and concludes that this moment becomes
larger for small $t$ of one of the two signs. But for $t<0$ the measure $H+t\Delta_\tau$ is negative at $\tilde c_1$ and $-\tilde c_2$. So only $t>0$ is allowed, and then the first derivative matters, too. We did not find a problem in the other steps, but we did not check all of them in
detail. They suggest that for $p>5$ the right form with an additional summand is the last expression in \cite[Corollary~1.7]{P15}, with two independent Poisson variables. For $Y=0$ the theorem is true: this is Theorem~\ref{thm:main}, and Section~\ref{sec:five} has a new proof.

\section{From sums to Poisson variables}\label{sec:poisson}

Let $G=\sum_jg_j\delta_{x_j}$ be a finite measure with finitely many different points $x_j\ne0$ and masses $g_j>0$. Let $\Pi_j$ be independent Poisson variables with the means $g_j/x_j^2$. We put
\begin{equation}\label{eq:YG}
  Y_G=\sum_jx_j\Bigl(\Pi_j-\frac{g_j}{x_j^2}\Bigr),\qquad\text{so}\qquad\E e^{itY_G}=\exp\int\frac{e^{itx}-1-itx}{x^2}\,G(dx) .
\end{equation}
The numbers $x_j$ are the jumps. We have $\E Y_G=0$, $\E Y_G^2=G(\RR)$ and $\E Y_G^4=3G(\RR)^2+\int x^2dG$. For $G=\lambda\delta_1$ we get $Y_G=\Pi_\lambda-\lambda$. We call $G$ \emph{one-sided} if all $x_j$ are positive.

\begin{lemma}\label{lem:poisson}
Let $p\ge q\ge3$, and let $X_1,\dots,X_n$ be independent with mean zero and finitely many values. Let $G$ be the measure with the mass $x^2\sum_i\PP(X_i=x)$ at every value $x\ne0$. Then $G(\RR)=B$, $\int|x|^{p-2}dG=A$ and
$\E|S|^q\le\E|Y_G|^q$.
\end{lemma}

This is known (Utev \cite[Theorem~4]{Utev}, see \cite[Theorem~A]{P15}). Here is a short proof.

\begin{proof}
The first two claims are clear. Let $f(x)=|x|^q$. Let $X$ be one of the $X_i$, let $Y$ be a variable with finite moments that is independent of all copies of $X$, and let $g_k=\E f(Y+X^{(1)}+\dots+X^{(k)})$ with independent copies $X^{(1)},X^{(2)},\dots$ of $X$. For $k\ge1$ the number
$g_{k+1}-2g_k+g_{k-1}$ is the mean of $\psi_y(X')$, where $X'$ is a copy of $X$, $y$ is a value of $Y+X^{(1)}+\dots+X^{(k-1)}$ and $\psi_y(z)=\E\bigl(f(y+X+z)-f(y+X)-f(y+z)+f(y)\bigr)$. We have $\psi_y(0)=0$, and
$\psi_y''(z)=\E f''(y+z+X)-f''(y+z)\ge0$, because $f''$ is convex and $\E X=0$. So $\E\psi_y(X')\ge\psi_y(0)=0$. Hence the sequence $(g_k)$ is convex, and $\E g_N\ge g_1$ for a Poisson variable $N$ with mean $1$ that is independent of the rest. In this way we replace one $X_i$ after the
other by a sum of $N$ copies of it. Such a sum has the same distribution as $\sum_xx\,\Pi_{i,x}$ with independent Poisson variables $\Pi_{i,x}$ with the means $\PP(X_i=x)$. Since $\E X_i=0$, the result is $Y_G$.
\end{proof}

\begin{lemma}\label{lem:limit}
Let $p>2$ and $A,B>0$, and let $c$ and $\lambda$ be as in \eqref{eq:cl}. For all large $n$ there are independent variables $X_1,\dots,X_n$ with mean zero, $\sum\E|X_i|^p=A$ and $\sum\E X_i^2=B$ such that $\E|X_1+\dots+X_n|^q\to c^q\,\E|\Pi_\lambda-\lambda|^q$ as $n\to\infty$, for every $q>0$.
\end{lemma}

\begin{proof}
Let $X_i=\gamma(\xi_i-\vartheta)$ with $\gamma>0$ and independent $\xi_i$, where $\xi_i$ is $1$ with probability $\vartheta$ and $0$ otherwise. The conditions are $n\gamma^2\vartheta(1-\vartheta)=B$ and $\gamma^{p-2}\bigl((1-\vartheta)^{p-1}+\vartheta^{p-1}\bigr)=A/B$. The second one gives $\gamma$ as a
continuous function of $\vartheta$ with $\gamma\to c$ for $\vartheta\to0$. So for large $n$ there is a solution $\vartheta=\vartheta_n$ of the first one, with $\vartheta_n\to0$ and $n\vartheta_n\to B/c^2=\lambda$. By Poisson's theorem $\xi_1+\dots+\xi_n$ tends to $\Pi_\lambda$ in distribution, and all moments are bounded.
\end{proof}

So the supremum in Theorem~\ref{thm:main} is at least $c^q\,\E|\Pi_\lambda-\lambda|^q$. For the upper bound we may assume that all $X_i$ have finitely many values, because every $X_i$ is a limit in $L_p$ of such variables
with mean zero. If we divide all $X_i$ by $c$, then $A$ and $B$ both become $\lambda$. So by Lemma~\ref{lem:poisson} it is enough to prove for $p\ge q\ge4$ and all $\lambda>0$ that
\begin{equation}\label{eq:goal}
  \E|Y_G|^q\le\E|\Pi_\lambda-\lambda|^q\qquad\text{if}\quad G(\RR)=\int|x|^{p-2}dG=\lambda .
\end{equation}
For $q=4$ this is true, because $\int x^2dG\le\lambda$ by H\"older's inequality.

\begin{proof}[Proof of Corollary~\textup{\ref{cor:constant}}]
For $A=B=1$ we have $c=\lambda=1$, so the best constant is at least $\E|\Pi_1-1|^p$. Conversely, let $\max(A,B^{p/2})=1$ and $\delta>0$. We add further independent variables with mean zero to the $X_i$ such that $A$ and $B$ both become $1+\delta$. This is possible with sufficiently many variables that have the
values $\pm a$ and $0$ only. By Jensen's inequality $\E|S|^p$ does not decrease. So it is at most the supremum for $A=B=1+\delta$, which tends to $\E|\Pi_1-1|^p$ as $\delta\to0$.
\end{proof}

\section{The proof for $p\ge q\ge5$}\label{sec:five}

We write $y\pw r=|y|^r\sgn y$. The first lemma compares $Y_G$ with a normal variable.

\begin{lemma}\label{lem:three}
Let $G$ be one-sided. Let $\varphi$ be a function with $|\varphi''(y)|\le C(1+|y|)^C$ for some $C$ whose second derivative $\varphi''$ is nondecreasing. Then $\E\varphi(Y_G)\ge\E\varphi(\sqrt{G(\RR)}\,Z)$. If $\varphi$ is also odd, then $\E\varphi(Y_G)\ge0$.
\end{lemma}

\begin{proof}
Let $\beta=\sqrt{G(\RR)}$, and let $Y_s=\sqrt{1-s}\,\beta Z+Y_{sG}$ for $0\le s\le1$, with independent summands. Then
\begin{align*}
  \frac d{ds}\,\E\varphi(Y_s)&=\int\E\,\frac{\varphi(Y_s+x)-\varphi(Y_s)-x\varphi'(Y_s)}{x^2}\,G(dx)-\frac{\beta^2}2\,\E\varphi''(Y_s)\\
  &=\int\!\int_0^1(1-\theta)\,\E\bigl(\varphi''(Y_s+\theta x)-\varphi''(Y_s)\bigr)\,d\theta\,G(dx) .
\end{align*}
This is not negative, because all jumps $x$ are positive.
\end{proof}

For $r\ge2$ the function $y\pw r$ is odd, and its second derivative $r(r-1)y\pw{r-2}$ is nondecreasing. (For $r=2$ it is $2\sgn y$, which is good enough for the lemma.) This is the only reason why we need $q\ge5$ in this section.

\begin{lemma}\label{lem:flip}
Let $q\ge5$, and let $Y_1=Y_{G_1}$ and $Y_2=Y_{G_2}$ be independent, with one-sided $G_1$ and $G_2$. Then $\E|Y_1-Y_2|^q\le\E|Y_1+Y_2|^q$.
\end{lemma}

\begin{proof}
Let $\Phi(y)=\E|Y_2+y|^q-\E|Y_2-y|^q$. This function is odd, and $\Phi'''(y)=q(q-1)(q-2)\,\E\bigl((Y_2+y)\pw{q-3}+(Y_2-y)\pw{q-3}\bigr)$. For fixed $y$ the function $s\mapsto(s+y)\pw{q-3}+(s-y)\pw{q-3}$ is odd, and its second derivative is nondecreasing.
So $\Phi'''\ge0$ by Lemma~\ref{lem:three}. We apply this lemma once more, now to $\Phi$ and $Y_1$, and get $\E\Phi(Y_1)\ge0$.
\end{proof}

\begin{lemma}\label{lem:shift}
Let $r\ge1$ and $s\ge0$, let $G$ be one-sided, and let $Y=Y_G$. Then $\E(Y+s)\pw{r+1}\ge0$ and $\E Y|Y+s|^r\ge0$.
\end{lemma}

\begin{proof}
For $s=0$ both claims are Lemma~\ref{lem:three} for $\varphi(y)=y\pw{r+1}$. The first claim follows for all $s\ge0$, because $y\pw{r+1}$ is increasing. For the second claim with $s>0$ let $(Y^t)_{0\le t\le1}$ be the process $Y^t=\sum_jx_j\bigl(\Pi_j(t)-tg_jx_j^{-2}\bigr)$ with independent Poisson
processes $\Pi_j(t)$ of intensity $g_jx_j^{-2}$. So $Y^1$ is distributed as $Y$, and $Y^t$ as $Y_{tG}$. For a Poisson variable $\Pi$ with mean $\theta$ and any $h$ we have $\E(\Pi-\theta)h(\Pi)=\theta\,\E\bigl(h(\Pi+1)-h(\Pi)\bigr)$. This gives
\[
  \E Y^t|Y^t+s|^r=t\,\E Q(s+Y^t),\qquad Q(y)=\int\frac{|y+x|^r-|y|^r}x\,G(dx) .
\]
We have $Q(y)\ge0$ for $y\ge0$. The path $s+Y^t$ starts at $s>0$, moves down continuously and jumps only upwards. So it cannot become negative before it is $0$. Let $R$ be the first time $t$ with $s+Y^t=0$ (and $R=\infty$ if there is none). After the time $R$ the process starts afresh. Hence
\[
  \E Q(s+Y^1)=\E\bigl(Q(s+Y^1);\,R>1\bigr)+\int_{[0,1]}\E Q(Y^{1-\rho})\;\PP(R\in d\rho) .
\]
The first term is not negative, because $s+Y^1>0$ for $R>1$. In the second one $\E Q(Y^t)=t^{-1}\E Y^t|Y^t|^r\ge0$ for $t>0$ by the case $s=0$, and $Q(0)\ge0$.
\end{proof}

\begin{lemma}\label{lem:concave}
Let $q\ge5$, let $G$ be one-sided, $Y=Y_G$, and $J(x)=x^{-2}\,\E\bigl(|Y+x|^q-|Y|^q-qx\,Y\pw{q-1}\bigr)$ for $x>0$. Then $J(x)$ is a nondecreasing and concave function of $x^{q-2}$.
\end{lemma}

\begin{proof}
We have $J(x)=q(q-1)\int_0^1(1-\theta)\,\E|Y+\theta x|^{q-2}d\theta$, so $J'(x)=q(q-1)(q-2)\int_0^1(1-\theta)\theta\,\E(Y+\theta x)\pw{q-3}d\theta\ge0$ by Lemma~\ref{lem:shift}. Let $D=x\frac d{dx}$. The second derivative of $J$ with respect to $x^{q-2}$ has the sign of
$x^2J''-(q-3)xJ'=D(D-q+2)J=x^{-2}(D-2)(D-q)(x^2J)$. From $(D-q)|Y+x|^q=-qY(Y+x)\pw{q-1}$ we get
\begin{align*}
  (D-2)(D-q)(x^2J)&=q(q-1)\,\E Y\Bigl(2\int_0^x|Y+s|^{q-2}ds-x|Y+x|^{q-2}-x|Y|^{q-2}\Bigr)\\
  &=-q(q-1)(q-2)(q-3)\int_0^xs(x-s)\,\E Y|Y+s|^{q-4}\,ds\le0 .
\end{align*}
The second line is the error term of the trapezoidal rule, and the sign comes from Lemma~\ref{lem:shift}.
\end{proof}

\begin{proof}[Proof of \eqref{eq:goal} for $q\ge5$]
Let $G$ be as in \eqref{eq:goal}. Then $Y_G=Y_1-Y_2$, where $Y_1$ and $Y_2$ collect the positive and the negative jumps. By Lemma~\ref{lem:flip} we may replace every jump $x_j$ by $|x_j|$. So let $G$ be one-sided. For $0\le s\le1$ let $G_s=(1-s)G+s\lambda\delta_1$, and let $J_s$ be the function
$J$ of Lemma~\ref{lem:concave} for $Y=Y_{G_s}$. As in the proof of Lemma~\ref{lem:three}
\[
  \frac d{ds}\,\E|Y_{G_s}|^q=\lambda J_s(1)-\int J_s(x)\,G(dx) .
\]
By Lemma~\ref{lem:concave} $J_s(x)$ is a nondecreasing concave function of $x^{q-2}$, and $x^{q-2}$ is a concave function of $x^{p-2}$, because $q\le p$. So $J_s(x)$ is a concave function of $x^{p-2}$. By Jensen's inequality for the probability measure $G/\lambda$ and by $\int x^{p-2}dG=\lambda$ the derivative is not
negative. For $s=1$ we have $Y_{G_1}=\Pi_\lambda-\lambda$.
\end{proof}

\section{The case $4<q<6$}\label{sec:four}

For $4<q<5$ the second derivative of $y\pw{q-3}$ is not monotone, and Lemma~\ref{lem:three} does not help. We now use a different method. It works for $4<q<6$.

Let $4<q<6$, and let $\lambda$ and $G$ be as in \eqref{eq:goal}. By H\"older's inequality we have $\int|x|^{q-2}dG\le\lambda$ and $\int x^2dG\le\lambda$. Let $\kappa=\lambda-\int x^2dG$, so $\kappa\ge0$.

\smallskip\noindent\emph{Moments as integrals.} There is a constant $c_q>0$ with
\begin{equation}\label{eq:power}
  |x|^q=c_q\int_0^\infty\Bigl(1-\frac{t^2x^2}2+\frac{t^4x^4}{24}-\cos tx\Bigr)\frac{dt}{t^{q+1}}\qquad(x\in\RR) .
\end{equation}
Indeed, the integrand is not negative, it is $O(t^{5-q})$ for small $t$ and $O(t^{3-q})$ for large $t$, and the substitution of $t/|x|$ for $t$ shows that the integral is a multiple of $|x|^q$. For $t,x>0$ let
\[
  U_t(x)=\frac{1-\cos tx}{x^2},\quad W_t(x)=\frac{tx-\sin tx}{x^2},\quad u=\int U_t(|x|)\,dG,\quad V=\int\sgn(x)\,W_t(|x|)\,dG .
\]
Then $\E e^{itY_G}=e^{-u-iV}$ by \eqref{eq:YG}. We take the mean of \eqref{eq:power} over the values of $Y_G$, and we also integrate \eqref{eq:power} with respect to $x^{-2}G(dx)$. Since $\E Y_G^2=\lambda$ and $\E Y_G^4=3\lambda^2+\int x^2dG$, the difference is
\[
  \E|Y_G|^q-\int|x|^{q-2}dG=c_q\int_0^\infty\Bigl(1-u-e^{-u}\cos V+\frac{\lambda^2t^4}8\Bigr)\frac{dt}{t^{q+1}} .
\]
For $G=\lambda\delta_1$ we have $u=u_0=\lambda z$ and $V=V_0=\lambda w$ with $z=1-\cos t$ and $w=t-\sin t$. We subtract the two formulas and use $\int|x|^{q-2}dG\le\lambda$. This gives
\begin{equation}\label{eq:delta}
  \E|\Pi_\lambda-\lambda|^q-\E|Y_G|^q\ge c_q\int_0^\infty\Delta_t\,\frac{dt}{t^{q+1}},\qquad\Delta_t=(e^{-u}\cos V+u)-(e^{-u_0}\cos V_0+u_0) .
\end{equation}
We will see that $\Delta_t\ge0$ for small $t$. This is not always true for large $t$, so we have to compare integrals.

\smallskip\noindent\emph{Expansion at the point $1$.} Let $\eta(x)=(x^2-1)/2$, $z'=t\sin t-2z$ and $w'=tz-2w$. Then $z'$ and $w'$ are the derivatives of $U_t$ and $W_t$ at $x=1$. So the functions
\[
  \hat U_t=U_t-z-z'\eta,\qquad\hat W_t=W_t-w-w'\eta,\qquad\hat Q_t=W_t^2-w^2-2ww'\eta
\]
have a double zero at $x=1$. If $F$ is a function on $(0,\infty)$ for which $F_\infty=\lim_{x\to\infty}x^{-2}F(x)$ exists, then we write $\langle F\rangle=\int F(|x|)\,G(dx)+\kappa F_\infty$. This is linear in $F$, and it is not negative for $F\ge0$. Since $\int\eta(|x|)\,G(dx)=-\kappa/2$, we have
\begin{equation}\label{eq:lin}
  u-u_0=\langle\hat U_t\rangle,\quad\int W_t(|x|)\,dG-V_0=\langle\hat W_t\rangle,\quad\lambda\int W_t(|x|)^2\,dG-V_0^2=\lambda\langle\hat Q_t\rangle .
\end{equation}

\begin{lemma}\label{lem:signs}
Let $x>0$. \textup{(a)} For $0<t\le2\pi$ we have $z'\le0$ and $\hat U_t(x)\ge0$. \textup{(b)} For $0<t\le\pi$ we have $w'\ge0$ and $\hat W_t(x)\le0$. \textup{(c)} $W_t(x)/t^3$ is a nonincreasing function of $t$.
\end{lemma}

\begin{proof}
(a) Let $F(s)=(1-\cos\sqrt s)/s$. Then $U_t(x)=t^2F(t^2x^2)$ and $z'=2t^4F'(t^2)$, and $z+z'\eta(x)$ comes from the tangent of $F$ at $t^2$. With $y=\sqrt s$ we get $F''(s)=n(y)/(4y^6)$, where $n(y)=y^2\cos y-5y\sin y+8-8\cos y$. We have $n(0)=n'(0)=0$ and $n''(y)=y(\sin y-y\cos y)\ge0$ for $y\le4.49$.
For $4.49\le y\le\frac32\pi$ we have $\cos y\ge-0.23$ and $\sin y\le-0.97$, so $n(y)>0$, and for $\frac32\pi\le y\le2\pi$ all terms of $n$ are $\ge0$. So $F$ is convex on $[0,4\pi^2]$. Moreover $F\ge0=F(4\pi^2)$. So $F$ is nonincreasing on $[0,4\pi^2]$, and on $[0,\infty)$ it is not below its tangents at points of $(0,4\pi^2]$.

(b) Let $H(s)=(\sqrt s-\sin\sqrt s)/s$, so $W_t(x)=t^2H(t^2x^2)$ and $w'=2t^4H'(t^2)$. Now $H''(s)=m(y)/(4y^6)$ with $m(y)=3y+y^2\sin y+5y\cos y-8\sin y$. We have $m(0)=m'(0)=0$ and $m''(y)=-y(\cos y+y\sin y)$. This is $\le0$ up to a point $y_1\in(2,\pi)$ and $\ge0$ on $[y_1,\pi]$, and $m'(\pi)=6-\pi^2<0$. So $m'\le0$ and $m\le0$ on $[0,\pi]$, and $H$ is concave on $[0,\pi^2]$. We
have $H'(\pi^2)=0$, and $H(s)\le1/\pi=H(\pi^2)$ for $s\ge\pi^2$, because $\pi|\sin y|\le y(y-\pi)$ for $y\ge\pi$. So $H$ is nondecreasing on $[0,\pi^2]$, and on $[0,\infty)$ it is not above its tangents at points of $(0,\pi^2]$.

(c) The derivative of $(y-\sin y)/y^3$ is $(3\sin y-2y-y\cos y)/y^4\le0$, because $\sin y\le y(2+\cos y)/3$ for $y\ge0$.
\end{proof}

\begin{lemma}\label{lem:cosine}
Let $\sigma(v)=\min\{(1-\cos v)/v,\,\sin v\}$ and $0<V_0\le\pi$. \textup{(a)} If $|V|\le V_0$, then $\cos V-\cos V_0\ge\sigma(V_0)(V_0-|V|)$. \textup{(b)} For all real $V$ we have $\cos V_0-\cos V\le\frac{\sin V_0}{2V_0}(V^2-V_0^2)$.
\end{lemma}

\begin{proof}
(a) Let $D(v)=\cos v-\cos V_0-\sigma(V_0)(V_0-v)$. If $V_0>\pi/2$, then $D\ge0$ on $[\pi/2,V_0]$, because the cosine is convex there and $\sigma(V_0)\le\sin V_0$. On $[0,\min(V_0,\pi/2)]$ the function $D$ is concave, $D(0)\ge0$, and we have just seen that it is $\ge0$ at the other end point.
(b) The function $-\cos\sqrt s$ is concave for $\sqrt s\le4.49$. So the claim is true for $|V|\le4.49$. For $|V|=\pi$ it says that the right side is at least $1+\cos V_0$. So it is true for $|V|\ge\pi$, too.
\end{proof}

\noindent\emph{A linear lower bound.} Let $T>0$ be the solution of $\lambda(T-\sin T)=\pi$. So $V_0\le\pi$ if and only if $t\le T$. Let $k=\lambda\sin(V_0)/(2V_0)$. We write $a^+=\max(a,0)$ and $a^-=\max(-a,0)$, and let $\chi=1$ for $t>2\pi$ and $\chi=0$ for $t\le2\pi$. We define two functions $\ell_t(x)$ and $n_t(x)$. For
$0<t\le\min(T,\pi)$ let
\[
  \ell_t=(1-e^{-u_0})\,\hat U_t-e^{-u_0}\sigma(V_0)\,\hat W_t,\qquad n_t=2e^{-u_0}\sigma(V_0)\,(t/T)^3\,W_T .
\]
For $\pi<t\le T$ let $n_t=0$ and
\[
  \ell_t=(1-e^{-u_0})\,\hat U_t-e^{-u_0}k\,\hat Q_t-\chi\bigl((1-\cos V_0)\,\hat U_t^-+u_0k\,\hat Q_t^+\bigr) .
\]
For $t>T$ let
\[
  \ell_t=(1-e^{-u_0})\,\hat U_t-e^{-u_0}\,|\hat W_t|-2\chi\,\hat U_t^-,\qquad n_t=-2e^{-u_0}\,W_t .
\]

\begin{lemma}\label{lem:linear}
Let $V_\pm(t)=\int_{\pm x>0}W_t(|x|)\,G(dx)$. If $V_-(T)\le V_+(T)$, then $\Delta_t\ge\langle\ell_t\rangle+\int_{x<0}n_t(|x|)\,G(dx)$ for all $t>0$.
\end{lemma}

\begin{proof}
With $\Phi(r)=e^{-r}-1+r$ we have
\[
  \Delta_t=\bigl(\Phi(u)-\Phi(u_0)\bigr)+e^{-u_0}(\cos V-\cos V_0)+(e^{-u_0}-e^{-u})(1-\cos V) .
\]
Since $\Phi$ is convex, the first term is at least $(1-e^{-u_0})(u-u_0)=(1-e^{-u_0})\langle\hat U_t\rangle$. For $t\le2\pi$ we have $u\ge u_0$ by Lemma~\ref{lem:signs}(a), and the last term is not negative. For $t>2\pi$ we use $e^{-u}-e^{-u_0}\le(u_0-u)^+\le\langle\hat U_t^-\rangle$ and $(u_0-u)^+\le u_0$. So the last term is at least $-2\langle\hat U_t^-\rangle$, and also at least
$-(1-\cos V_0)\langle\hat U_t^-\rangle-u_0(\cos V_0-\cos V)^+$. For the middle term let $V_\#=V_++V_-=\int W_t(|x|)\,G(dx)$. Then $|V|=V_\#-2\min(V_+,V_-)$.

\emph{Let $t\le\min(T,\pi)$.} By \eqref{eq:lin} and Lemma~\ref{lem:signs}(b) $V_0-V_\#=\langle-\hat W_t\rangle\ge0$. By Lemma~\ref{lem:signs}(c) and by the assumption $\min(V_+,V_-)\ge(t/T)^3\,V_-(T)$. So $\cos V-\cos V_0\ge\sigma(V_0)\bigl(\langle-\hat W_t\rangle+2(t/T)^3V_-(T)\bigr)$ by Lemma~\ref{lem:cosine}(a).

\emph{Let $\pi<t\le T$.} By the Cauchy-Schwarz inequality $V^2\le V_\#^2\le\lambda\int W_t(|x|)^2\,G(dx)$. So $\cos V_0-\cos V\le k\langle\hat Q_t\rangle\le k\langle\hat Q_t^+\rangle$ by Lemma~\ref{lem:cosine}(b).

\emph{Let $t>T$.} Then $|\cos V-\cos V_0|\le\bigl||V|-V_0\bigr|\le|V_\#-V_0|+2\min(V_+,V_-)\le\langle|\hat W_t|\rangle+2V_-(t)$.
\end{proof}

\begin{proposition}\label{prop:two}
For all $\lambda>0$, $x>0$ and $\tau>0$ we have
\begin{equation}\label{eq:PN}
  \textup{(P)}\quad\int_0^\tau\ell_t(x)\,\frac{dt}{t^5}\ge0\qquad\text{and}\qquad\textup{(N)}\quad\int_0^\tau\bigl(\ell_t(x)+n_t(x)\bigr)\frac{dt}{t^5}\ge0 .
\end{equation}
\end{proposition}

This proposition does not contain $q$. Its proof is the computer-assisted part, see the next section. The integrals converge, because $\ell_t(x)$ and $n_t(x)$ are $O(t^6)$ for $t\to0$.

\begin{proof}[Proof of \eqref{eq:goal} for $4<q<6$]
If we reflect $G$, then $Y_G$ becomes $-Y_G$. So we may assume that $V_-(T)\le V_+(T)$. Let $L_t$ be the lower bound for $\Delta_t$ in Lemma~\ref{lem:linear}, and let $I(\tau)=\int_0^\tau L_t\,t^{-5}dt$. If we divide (P) by $x^2$ and let $x\to\infty$, then we get (P) for the limits
$(\ell_t)_\infty$, too. So $I(\tau)\ge0$ for all $\tau>0$. Since $t^{4-q}=(q-4)\int_t^\infty\tau^{3-q}d\tau$, we have
\[
  \int_0^\infty\Delta_t\,\frac{dt}{t^{q+1}}\ge\int_0^\infty L_t\,\frac{dt}{t^{q+1}}=(q-4)\int_0^\infty\tau^{3-q}\,I(\tau)\,d\tau\ge0 .
\]
The integrals converge absolutely, because $L_t$ is $O(t^6)$ for $t\to0$ and $O(t)$ for $t\to\infty$. Now \eqref{eq:goal} follows from \eqref{eq:delta}.
\end{proof}

With Section~\ref{sec:five} and Lemma~\ref{lem:limit} this completes the proof of Theorem~\ref{thm:main}, up to Proposition~\ref{prop:two}.

\section{The two inequalities}\label{sec:computer}

We first prove three facts by hand. They leave a set of parameters $(\lambda,x)$ that a computer can treat.

\smallskip\noindent\emph{Step 1: If $t\le1$ and $t>T$, then $\ell_t(x)\ge0$.} Let $F$ and $H$ be as in the proof of Lemma~\ref{lem:signs}, $s=t^2x^2$ and $s_0=t^2$. Then $\hat U_t(x)=t^2R_F$ and $-\hat W_t(x)=t^2R_H$, where $R_F\ge0$ and $R_H\ge0$ are the distances of $F(s)$ and $H(s)$ from the
tangents at $s_0$. The power series of $F$ gives $F''\ge0.0016$ on $[0,9]$ and $F'(s_0)\le-0.038$. So $R_F\ge0.0008(s-s_0)^2$ for $s\le9$. For $s\ge9$ we have $R_F\ge0.0056s$: for $s\le4\pi^2$ by convexity, and for larger $s$ because $F(s)\ge0$ and $F(s_0)\le\frac12$. The formula for $H''$
gives $|H''(s)|\le5s^{-3/2}$ for all $s$, and $|H''(s)|\le0.06s^{-3/2}$ for $s\le1$. So $R_H\le2.5(s-s_0)^2/t^3$. (For $s\le s_0/4$ use $R_H\le H(s_0)\le t/6$.) For $s\ge9$ we have $R_H\le H(s_0)+H'(s_0)s\le0.102s/t$. Hence $|\hat W_t(x)|\le3125\,t^{-3}\,\hat U_t(x)$ in all cases. But $t>T$ means
$\lambda w>\pi$, so $u_0>\pi z/w\ge\frac{3\pi}t(1-\frac{t^2}{12})>8.6/t$ and $e^{u_0}-1\ge3125\,t^{-3}$. So $e^{-u_0}|\hat W_t(x)|\le(1-e^{-u_0})\hat U_t(x)$.

\smallskip\noindent\emph{Step 2: \textup{(N)} follows from \textup{(P)} if $\lambda\le0.02$ and $x\ge0.05$.} For $\tau\le T$ this is clear, because $n_t\ge0$ for $t\le T$. For $\tau>T$ it is enough that
\begin{equation}\label{eq:gain}
  \frac{W_T(x)}{T^3}\int_0^{\min(T,\pi)}e^{-u_0}\sigma(V_0)\,\frac{dt}{t^2}\ge\int_T^\infty e^{-u_0}\,W_t(x)\,\frac{dt}{t^5} .
\end{equation}
Let $\gamma$ be the integral on the left. Here $T\ge\pi/\lambda-1>156$ and $\lambda T>3.12$. For $t\le\pi$ we have $e^{-u_0}\ge0.96$ and $\sigma(V_0)\ge0.499\,\lambda w$, and $\int_0^\pi wt^{-2}dt\ge\frac{\pi^2}{12}-\frac{\pi^4}{480}>0.619$. So $\gamma\ge0.29\lambda$. From $tx-1\le x^2W_t(x)\le tx+1$ and $Tx\ge7.8$ we see that the left side of \eqref{eq:gain} is at least
$\frac1{xT^3}\bigl(1-\frac1{Tx}\bigr)T\gamma\ge\frac{0.78}{xT^3}$, and the right side is at most $\frac1{xT^3}\bigl(\frac13+\frac1{4Tx}\bigr)\le\frac{0.37}{xT^3}$.

\smallskip\noindent\emph{Step 3: \textup{(N)} follows from \textup{(P)} if $\lambda\ge5$.} Again we need \eqref{eq:gain}. Here $T<1.63$, because $5(1.63-\sin1.63)>\pi$. By Lemma~\ref{lem:signs}(c) $W_t(x)\le(t/T)^3\,W_T(x)$ for $t\ge T$. So it is enough that $\gamma\ge h$ with $h=\int_T^\infty e^{-u_0}t^{-2}dt$.
We have $\sigma(v)\ge\frac v2-\frac{v^3}{24}$ for $0\le v\le2.3$, $\frac{t^3}6-\frac{t^5}{120}\le w\le\frac{t^3}6$ and $z\le\frac{t^2}2$. For $t\le t_1=(13.8/\lambda)^{1/3}$ we have $V_0\le2.3$, so $t_1<T$. Hence
\begin{align*}
  \gamma&\ge\int_0^{t_1}e^{-\lambda t^2/2}\,\frac{\lambda t}{12}\,dt-\int_0^\infty e^{-\lambda t^2/2}\Bigl(\frac{\lambda t^3}{240}+\frac{\lambda^3t^7}{5184}\Bigr)dt\\
  &\ge\frac1{12}\bigl(1-e^{-2.87\lambda^{1/3}}\bigr)-\frac1\lambda\Bigl(\frac1{120}+\frac1{108}\Bigr)>0.079 .
\end{align*}
For $h$ we first look at $t>\pi$, where $e^{-u_0}\le e^{-5z}$. We write $t=2\pi j+s$ with $j\ge1$ and $|s|\le\pi$. The mean of $(2\pi j+s)^{-2}$ and $(2\pi j-s)^{-2}$ increases with $|s|$, and $e^{-5(1-\cos s)}$ decreases with $|s|$. So by Chebyshev's inequality for monotone functions this part is at most
$\frac{M}{\pi}$, where $M=0.1835..$ is the mean of $e^{-5(1-\cos s)}$ over a period. For $T<t<\pi$ we have $\lambda z\ge\lambda(1-\cos T)=\pi\,\frac{1-\cos T}{T-\sin T}\ge\frac{3\pi}T-\frac{\pi T}4$. So this part is at most $T^{-1}\exp(-\frac{3\pi}T+\frac{\pi T}4)$, which increases with $T$ and is at most $0.007$ for
$T\le1.63$. Together $h<0.066<\gamma$.

\smallskip\noindent\emph{Step 4: The computation.} It remains to show \textup{(P)} for all $\lambda,x>0$, and \textup{(N)} for $0.02\le\lambda\le5$ and all $x>0$ and for $\lambda\le0.02$ and $x\le0.05$. This is done by two programs, \file{verify.cpp} and \file{interval.cpp}. They share no code, and they use different boxes and different formulas. Each
of them covers all these parameters by boxes. For every box it computes lower bounds for the integrals in \eqref{eq:PN} that are true for all $(\lambda,x)$ in the box and for all $\tau$, and it checks that they are positive.

For this an interval for $t$ is divided into cells. In every cell the program computes a number that is a lower bound of $\ell_t(x)$, or of $\ell_t(x)+n_t(x)$, for all $t$ in the cell and all $(\lambda,x)$ in the box. It multiplies
this number by the integral of $t^{-5}$ over the cell, and adds up. If the partial sums at the ends of all cells are positive, then the inequality is true for all $\tau$, because the bound has a constant sign in every cell. The part before the first cell is not negative by Lemma~\ref{lem:signs} and Step~1. After the last cell all negative terms are bounded by simple formulas.

The coefficients in $\ell_t$ and $n_t$ are easy to bound in a box, because $(1-e^{-\lambda z})/\lambda$, $e^{-\lambda z}\sigma(\lambda w)/\lambda$, $e^{-\lambda z}\sin(\lambda w)/(\lambda w)$ and $e^{-\lambda z}/\lambda$ are nonincreasing functions of $\lambda$. If both $t\le T$ and $t>T$ occur in a cell and a box, then the smaller one of the two bounds is used. The functions
$\hat U_t$, $\hat W_t$ and $\hat Q_t$ have a double zero at $x=1$, so near this point one has to divide them by $(x-1)^2$ or by $(x^2-1)^2$. Here the programs differ.
\begin{itemize}
\item The program \file{verify.cpp} uses Taylor's formula of order two in $t$ and $x$ with explicit bounds for the derivatives. These come from $\frac{1-\cos y}{y^2}=\int_0^1(1-\theta)\cos(\theta y)\,d\theta$ and $\frac{y-\sin y}{y^2}=\int_0^1(1-\theta)\sin(\theta y)\,d\theta$. It uses double precision, and every bound contains an allowance that is much larger than its rounding error.
\item The program \file{interval.cpp} uses interval arithmetic with outward rounding, also for the sine, the cosine and the exponential function; only the final sums are added in double precision, with an explicit allowance. The variation in a box is bounded with the derivatives, which are computed in intervals, too. For $0.6\le x\le1.8$ it uses formulas without a singularity at $x=1$: if $E_1+iE_2=t^2\int_0^1(1-\theta)\,e^{it(1+\theta(x-1))}d\theta$, then
\[
  \frac{x^2\hat U_t(x)}{(x^2-1)^2}=z-\frac{t\sin t}2+\frac{E_1-\frac12t\sin t}{(x+1)^2},\qquad\frac{x^2\hat W_t(x)}{(x^2-1)^2}=w-\frac{tz}2+\frac{E_2-\frac12tz}{(x+1)^2},
\]
and $\hat Q_t=(w'\eta)^2+\hat W_t\cdot(W_t+w+w'\eta)$.
\end{itemize}
For very small $x$ both programs also use that the integral of $W_t(x)^2\,t^{-5}$ over all $t>0$ does not depend on $x$. It is $\int_0^\infty(y-\sin y)^2y^{-5}dy=\frac1{12}(4\log2-1)$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
 & \file{verify.cpp} & \file{interval.cpp}\\
\midrule
cells for $t$ & $84701$ in $[0.3,3000]$ & $14134$ in $[0.5,2000]$\\
intervals for $x$ & $551$ & $826$\\
intervals for $\lambda$ in (P) & $102$ & $386$\\
intervals for $\lambda$ in (N) & $190$ & $384$\\
$\rho$ for (P) & $0.073$ & $0.133$\\
$\rho$ for (N) & $0.175$ & $0.129$\\
\bottomrule
\end{tabular}
\caption{The two programs. The intervals for $\lambda$ in (N) cover $[0.02,5]$; there is one more, $(0,0.02]$, for $x\le0.05$. For $|x-1|\le0.002$ the program \file{verify.cpp} proves (N) for the integral of $n_t$ alone.}\label{tab:boxes}
\end{table}

Table~\ref{tab:boxes} shows the result. Every partial sum for $\tau\ge\pi$ is at least $\rho$ times the sum of its positive terms, and the partial sums for $\tau<\pi$ are not negative. So both inequalities are proved with a margin of several percent. By numerical integration at many points, the integral in (P) for $\tau\ge\min(T,\pi)$ is never smaller than $0.30$ times the one for
$\tau=\min(T,\pi)$.\qed

\section{Two questions, and the programs}

\noindent\emph{Question 1.} Is there a proof for $4<q<5$ without a computer? By the arguments of Section~\ref{sec:five} it would be enough to show two inequalities for centered compound Poisson variables $Y$, $Y_1$, $Y_2$ that have only positive jumps: $\E Y|Y|^a\ge0$ for $0<a<1$, and Lemma~\ref{lem:flip} for $4<q<5$. In all our numerical tests they are true.

\smallskip\noindent\emph{Question 2.} What is the supremum of $\E|Y+S|^p$ for given $A$, $B$ and $Y$ with $\E Y=0$? The formulas that were expected for $3<p<4$ and for $p>4$ are not true for all $Y$, see \cite[Theorem~4]{Companion} and Section~\ref{sec:extra}.

\smallskip\noindent\emph{The programs.} The programs \file{verify.cpp} and \file{interval.cpp} (C++, no libraries, about five minutes and one minute) are part of the proof for $4<q<5$. They share no code, and each of them alone would be enough. Two Python programs without packages are not part of the proofs. The program \file{counterexample.py} checks Proposition~\ref{prop:extra} with exact fractions. The program \file{second\_check.py} shares no code with the others. It tests Theorem~\ref{thm:main} for random families of
variables, the examples in Section~\ref{sec:extra}, the steps of Sections~\ref{sec:five} to~\ref{sec:computer} at random points, and the integrals in \eqref{eq:PN} by numerical integration.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}